\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[hmargin=27.5mm,vmargin=30.5mm,headheight=14pt,headsep=12pt,footskip=24pt]{geometry}
\usepackage{xcolor}
\definecolor{linkink}{RGB}{24,64,94}
\usepackage[unicode,pdfencoding=auto,psdextra,colorlinks=true,
  linkcolor=linkink,citecolor=linkink,urlcolor=linkink]{hyperref}
\hypersetup{pdftitle={Spectral measures for all phases of the Thue--Morse Hamiltonian},
  pdfsubject={Phase dependence, unbounded trace orbits and singular continuity},
  pdfkeywords={Thue-Morse, spectral measure, subordinacy, reflection, trace polynomial}}
\usepackage[open,openlevel=2]{bookmark}
\newtheorem{theorem}{Theorem}
\newtheorem*{corollary}{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{localtheorem}[lemma]{Theorem}
\makeatletter
\newcommand{\ResultBookmark}[2]{\bookmark[level=#1,dest=\@currentHref]{#2}}
\makeatother
\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}
\numberwithin{equation}{section}
\renewcommand{\theequation}{\ifcase\value{section}\else\thesection.\fi\arabic{equation}}
\DeclareMathOperator{\tr}{tr}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\SI}{\Sigma_{\mathrm I}}
\newcommand{\Bounded}{\mathcal B}
\newcommand{\Uret}{\mathcal U_{\mathrm{ret}}}
\newcommand{\Dopen}{\mathcal I}
\newcommand{\Expct}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Rest}{\Sigma_{\mathrm{rem}}}
\newcommand{\Os}{\mathcal O_{\mathrm s}}
\newcommand{\Oa}{\mathcal O_{\mathrm a}}
\newcommand{\II}{\Sigma_{\mathrm{II}}}
\newcommand{\III}{\Sigma_{\mathrm{III}}}
\newcommand{\Dimo}{\dim_{\mathrm H}}
\newcommand{\id}{\mathbf 1}
\newcommand{\T}{\mathsf T}
\newcommand{\vecu}[2]{\begin{pmatrix}#1\\#2\end{pmatrix}}
\newcommand{\mx}[4]{\begin{pmatrix}#1&#2\\#3&#4\end{pmatrix}}
\newcommand{\Om}{\Omega_{\mathrm{TM}}}
\newcommand{\wh}{\widehat\omega}
\newcommand{\HH}{\widehat H}
\newcommand{\VV}{\widehat V}
\newcommand{\mm}{\widehat\mu}
\newcommand{\UU}{\widehat U}
\newcommand{\ProofPage}[2]{\hyperref[pf:#1]{#2, p.~\pageref*{pf:#1}}}
\newcommand{\scrR}{\mathcal R}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textup{doi:}\nolinkurl{#1}}}
\title[Spectral measures for all Thue--Morse phases]{Spectral measures for all phases of the\\
Thue--Morse Hamiltonian}
\date{}

\begin{document}
\begin{abstract}
For every nonzero coupling and every Thue--Morse phase, the set of
bounded trace orbits has zero spectral projection. Symmetric and
antisymmetric phases give full spectral mass to the type-II and
type-III sets of Liu, Qu and Yao, respectively. Both sets have
Hausdorff dimension zero. For all other phases, and for the density
of states, almost every orbit is unbounded and returns to two
consecutive bands infinitely often. All phases have purely singular
continuous spectrum. We use reflection, subordinacy and estimates
on the spectral mass of intervals specified by trace signs.
\end{abstract}
\maketitle

\section*{Introduction}
All Thue--Morse potentials have the same spectrum. How do their
spectral measures depend on the phase? Queff\'elec raises this
question for substitution Hamiltonians \cite[pp.~304, 309]{Que}.
We show that even two phases agreeing on the entire right half-line
can have mutually singular maximal spectral types.

\subsection*{The family and its spectral measures}
Let $\zeta(a)=ab$ and $\zeta(b)=ba$. A bar interchanges $a$ and $b$.
The words $W_k=\zeta^k(a)$ and $\overline W_k=\zeta^k(b)$ have
length $2^k$. The identity $W_{k+1}=W_k\overline W_k$ makes the
$W_k$ nested prefixes of the one-sided fixed point
\[
 x=x_1x_2\cdots=\lim_{k\to\infty}W_k=abbabaab\,baababba\cdots .
\]
Let $\mathcal L$ be the set of finite contiguous subwords of $x$.
Following S\"ut\H{o} \cite[\S\S2 and~6.1]{Suto}, we work in the
two-sided hull with its left shift,
\begin{equation}\label{eq:hull}
 \Om=\{\xi\in\{a,b\}^{\Z}:\xi_p\cdots\xi_q\in\mathcal L
                      \text{ for all }p\le q\},\qquad (S\xi)_j=\xi_{j+1}.
\end{equation}
A \emph{phase} is a point of $\Om$. Convergence means eventual
agreement on every finite interval. Fix $\lambda\in\R\setminus\{0\}$
and put $g(a)=1$, $g(b)=-1$. On $\ell^2(\Z)$ define the bounded
self-adjoint operator $H_\xi$ by
\begin{equation}\label{eq:family}
 V_\xi(j)=\lambda g(\xi_j),\qquad
 (H_\xi u)(j)=u(j+1)+u(j-1)+V_\xi(j)u(j).
\end{equation}
Every legal word occurs in some $W_k$, hence in both blocks of
level $k+1$ and in every factor of length $2^{k+2}$. This gives
minimality. Translating finitely supported approximate eigenvectors
gives a common spectrum $\Sigma$ by the Weyl criterion \cite[\S6.2]{Suto}.

\smallskip
For $f\in\ell^2(\Z)$ and a Borel set $F\subseteq\R$, put
\begin{equation}\label{eq:measures}
 \mu_{\xi,f}(F)=\langle f,\id_F(H_\xi)f\rangle,\qquad
 m_\xi=\tfrac12(\mu_{\xi,\delta_0}+\mu_{\xi,\delta_1}).
\end{equation}
Here $\delta_j$ denotes the unit vector at site $j$.
The probability $m_\xi$ represents the maximal spectral type
\cite[Eq.~(5.10)]{Suto}. Indeed,
\begin{equation}\label{eq:maximal}
 m_\xi(F)=0\quad\Longleftrightarrow\quad \id_F(H_\xi)=0.
\end{equation}
A projection commuting with $H_\xi$ that annihilates two adjacent
site vectors annihilates every $\delta_j$ by \eqref{eq:family}.
This proves \eqref{eq:maximal}. Thus $\mu_{\xi,f}\ll m_\xi$ and
$\operatorname{supp}m_\xi=\Sigma$. A set \emph{carries} a measure
if its complement has measure zero.

\clearpage
\subsection*{Two extensions of the same right half-line}
We place a cut between sites $0$ and $1$. Put $\eta=\zeta^2$, so
$\eta(a)=abba$ and $\eta(b)=baab$. Consider the phases
\begin{equation}\label{eq:pair}
 \omega=\lim_{n\to\infty}\big(\eta^n(a)\mid\eta^n(a)\big),\qquad
 \wh=\lim_{n\to\infty}\big(\eta^n(b)\mid\eta^n(a)\big).
\end{equation}
Both pairs $aa,ba$ occur in $W_3$, and $\eta(c)$ begins and ends
in $c$. Hence the centered words are legal and nested. Their limits
belong to $\Om$. This check at the junction is important for a
two-sided extension \cite[\S6.1]{Suto}. The words $\eta^n(c)$ are
palindromes, so the two left halves are the reflection of $x$ and
its complement, respectively. Lemma~\ref{lem:cuts} will show that
these are the only two extensions of $x$.

Write $w_j=g(x_j)$ for $j\in\N=\{1,2,\ldots\}$, $V=V_\omega$,
$\VV=V_{\wh}$, $\mu_f=\mu_{\omega,f}$ and $\mm_f=\mu_{\wh,f}$.
The two operators and their maximal measures are as follows.
\begin{center}
\renewcommand{\arraystretch}{1.18}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcc@{}}
\toprule
 & Symmetric phase $\omega$ & Antisymmetric phase $\wh$\\
\midrule
Sites $-3,\ldots,4$ & $abba\mid abba$ & $baab\mid abba$\\
Right half, $j\ge1$ & $V(j)=\lambda w_j$ & $\VV(j)=\lambda w_j$\\
Left half, $j\ge1$ & $V(1-j)=V(j)$ & $\VV(1-j)=-\VV(j)$\\
Operator & $H=H_\omega$ & $\HH=H_{\wh}$\\
Maximal measure & $\mu=m_\omega=\mu_{\delta_1}$
 & $\mm=m_{\wh}=\tfrac12(\mm_{\delta_0}+\mm_{\delta_1})$\\
\bottomrule
\end{tabular*}
\end{center}
Indeed, let $(\scrR u)(j)=u(1-j)$ and $(\mathcal D u)(j)=(-1)^ju(j)$.
Then $\scrR H\scrR=H$, so $\mu_{\delta_0}=\mu_{\delta_1}$. In the
second case $(\mathcal D\scrR)\HH(\mathcal D\scrR)^{-1}=-\HH$, whence
$\mm_{\delta_0}(F)=\mm_{\delta_1}(-F)$. The two site measures have
different first moments, $-\lambda$ and $\lambda$. Their average
$\mm$ is even.

We will also need their translates and complements. Denote these
two families by
\begin{equation}\label{eq:orbits}
 \Os=\{S^p\omega,S^p\overline\omega:p\in\Z\},\qquad
 \Oa=\{S^p\wh,S^p\overline{\wh}:p\in\Z\}.
\end{equation}
These are exactly the phases whose potentials satisfy, respectively,
\[
 V_\xi(h-j)=V_\xi(j)\quad\text{or}\quad
 V_\xi(h-j)=-V_\xi(j)\qquad(j\in\Z)
\]
for some fixed integer $h$. We prove this after Lemma~\ref{lem:cuts}.

\subsection*{The trace sets}
The right half-line of \eqref{eq:pair} defines a single sequence
of trace polynomials for the entire hull. For $E\in\R$ and
$j,k\ge1$, set
\begin{equation}\label{eq:transfer}
 T_j(E)=\mx{E-\lambda w_j}{-1}{1}{0},\qquad
 P_j=T_j\cdots T_1,\quad P_0=I,\quad t_k=\tr P_{2^k}.
\end{equation}
The traces are taken on the fixed words $W_k$, regardless of the
phase at which the measure is evaluated. Put
$\sigma_k=\{E:|t_k(E)|\le2\}$. Following Liu, Qu and Yao \cite{LQY},
write
\begin{equation}\label{eq:types}
 \begin{aligned}
 \SI&=\{E\in\Sigma:t_k(E)=0\text{ for some }k\ge1\},\\
 \II&=\{E\in\Sigma:E\in\sigma_{2n}\setminus\sigma_{2n+1}
                  \text{ for all large }n\},\\
 \III&=\{E\in\Sigma:E\in\sigma_{2n+1}\setminus\sigma_{2n}
                  \text{ for all large }n\}.
 \end{aligned}
\end{equation}
All three sets are dense in $\Sigma$ \cite[p.~5]{LQY},
and $\SI$ is countable.
Put
\begin{equation}\label{eq:rem}
 \Rest=\Sigma\setminus(\SI\cup\II\cup\III),\qquad
 \Bounded=\{E\in\Sigma:\sup_{k\ge1}|t_k(E)|<\infty\}.
\end{equation}
At least one of every two consecutive bands contains a given
spectral energy, by \eqref{eq:bands}. Unless membership eventually
alternates, both contain it infinitely often. Thus
\begin{equation}\label{eq:returns}
 \Sigma\setminus(\II\cup\III)
 =\Sigma\cap\bigcap_{r\ge1}\bigcup_{k\ge r}(\sigma_k\cap\sigma_{k+1}).
\end{equation}
A zero of $t_k$ forces $t_j=2$ for $j\ge k+2$ by \eqref{eq:rec}.
Thus $\SI\subset\Bounded$. Write $\Uret=\Rest\setminus\Bounded$ for
the unbounded orbits with infinitely many such returns.

\clearpage
\subsection*{Results}
Fix $\lambda\in\R\setminus\{0\}$. The two extensions of $x$ have
identical transfer matrices on the right half-line, yet their
spectral measures are mutually singular.

\begin{theorem}[Symmetric phase]\label{thm:sym}
\ResultBookmark{2}{Theorem \thetheorem. Symmetric phase}
The spectrum of $H$ is purely singular continuous.
We have $\mu(\II)=1$, and $\II$ carries every scalar spectral
measure $\mu_f$. For $\mu$-almost every $E$,
\begin{equation}\label{eq:symlimit}
 t_{2n}(E)\longrightarrow0,\qquad t_{2n+1}(E)\longrightarrow-\infty .
\end{equation}
\end{theorem}

\begin{theorem}[Antisymmetric phase]\label{thm:anti}
\ResultBookmark{2}{Theorem \thetheorem. Antisymmetric phase}
The spectrum of $\HH$ is purely singular continuous.
We have $\mm(\III)=1$, and $\III$ carries every scalar spectral
measure $\mm_f$. For $\mm$-almost every $E$,
\begin{equation}\label{eq:antilimit}
 t_{2n}(E)\longrightarrow-\infty,\qquad t_{2n+1}(E)\longrightarrow0 .
\end{equation}
\end{theorem}

Both conclusions extend to the respective families in \eqref{eq:orbits}.
Translation gives unitary equivalence, and
$H_{\bar\xi}=-\mathcal D H_\xi\mathcal D$ reflects the energy.
Each $t_k$ is even by \eqref{eq:rec}. The two families are disjoint
since $\II\cap\III=\varnothing$.

\begin{theorem}[Phases with neither symmetry]\label{thm:other}
\ResultBookmark{2}{Theorem \thetheorem. Phases with neither symmetry}
For every $\xi\in\Om\setminus(\Os\cup\Oa)$, the spectrum of
$H_\xi$ is purely singular continuous and
\begin{equation}\label{eq:third}
 \id_{\Bounded\cup\II\cup\III}(H_\xi)=0,\qquad m_\xi(\Uret)=1.
\end{equation}
For every scalar spectral measure, almost every $E$ satisfies
$\sup_k|t_k(E)|=\infty$ and belongs to $\sigma_k\cap\sigma_{k+1}$
for infinitely many $k$.
\end{theorem}

\smallskip
\noindent\textbf{Distribution of spectral mass.}
In particular $\id_{\Bounded}(H_\xi)=0$ for \emph{every} phase.
The table gives the masses under $m_\xi$, or under
$\mu_{\xi,f}$ for any unit vector $f$, by \eqref{eq:maximal}.
\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}lcccc@{}}
\toprule
Phase & $\Bounded$ & $\II$ & $\III$ & $\Uret$\\
\midrule
$\xi\in\Os$ & $0$ & $1$ & $0$ & $0$\\
$\xi\in\Oa$ & $0$ & $0$ & $1$ & $0$\\
$\xi\notin\Os\cup\Oa$ & $0$ & $0$ & $0$ & $1$\\
\bottomrule
\end{tabular*}
\end{center}
\smallskip
\noindent Measures in different rows are mutually singular.
The last row specifies a common carrier without implying equivalence
of the spectral types. Since each shift orbit is dense and translation
preserves maximal spectral type, the types represented by $\mu$ and
$\mm$ each occur on a dense set of phases.

\smallskip
\phantomsection
\ResultBookmark{2}{Hausdorff dimension of the two trace sets}
\noindent\textbf{Hausdorff dimension} (Theorem~\ref{thm:dim}).
The two carriers in the first two rows satisfy
\begin{equation}\label{eq:dimensionintro}
  \Dimo\II=\Dimo\III=0,\qquad
  \mathcal H^s(\II\cup\III)=0\quad(s>0).
\end{equation}
Liu, Qu and Yao proved the type-II assertion
\cite[p.~8, after Eq.~(1.19)]{LQY}. Section~\ref{sec:common}
gives a common covering argument for both sets.

\smallskip
\noindent\textbf{Phase averaging.}
Let $\rho$ be the unique shift-invariant probability on $\Om$
\cite[\S6.1]{Suto}. By shift invariance, the density of states
measure $\nu$ is given on Borel sets $F$ by
\begin{equation}\label{eq:dos}
 \nu(F)=\int_{\Om}\mu_{\xi,\delta_0}(F)\,d\rho(\xi)
       =\int_{\Om}m_\xi(F)\,d\rho(\xi).
\end{equation}

\phantomsection
\begin{corollary}[Density of states]\label{cor:dos}
\ResultBookmark{2}{Corollary. Density of states}
The density of states measure satisfies
\begin{equation}\label{eq:doscarrier}
       \nu(\Bounded\cup\II\cup\III)=0,\qquad \nu(\Uret)=1 .
\end{equation}
The measures $\mu$, $\mm$ and $\nu$ are pairwise mutually singular
and all have support $\Sigma$.
\end{corollary}
\begin{proof}
Every orbit is infinite by minimality and the aperiodicity of $x$
proved in Section~\ref{sec:common}. Invariance forces $\rho$ to be
nonatomic, so the countable set $\Os\cup\Oa$ is $\rho$-null.
Integrating the conclusion of Theorem~\ref{thm:other} in \eqref{eq:dos} gives
\eqref{eq:doscarrier}. Theorems~\ref{thm:sym} and~\ref{thm:anti}
now give three disjoint carriers. Every open interval meeting
$\Sigma$ has positive $m_\xi$-measure for every $\xi$ and hence
positive $\nu$-measure by \eqref{eq:dos}. Thus $\operatorname{supp}\nu=\Sigma$.
\end{proof}

\clearpage
\subsection*{Relation to earlier work}
Axel and Peyri\`ere \cite{AP} studied extended states in a
harmonic chain with Thue--Morse masses. For the Schr\"odinger
operator, Bellissard \cite{Bell} investigated spectral gaps, and
Bovier and Ghez \cite[\S IV.2]{BG} derived the trace map.
The common spectrum has zero Lebesgue measure for $\lambda\ne0$
\cite{DL,LTWW}. Liu and Qu \cite{LQ} obtained a positive lower
bound on its Hausdorff dimension, uniform in the coupling.
Liu and Lv \cite[Theorem~1]{LL} prove in a recent preprint that
$\Dimo\Sigma=1$. Thus the sets in \eqref{eq:dimensionintro} have
dimension zero even though their common closure has dimension one.

Liu, Qu and Yao \cite[Theorems~1.3--1.7]{LQY} investigated the
symmetric operator $H$. At type-II energies they found a solution
subordinate at both ends. At type-III energies the two subordinate
lines are distinct. They also showed that the lower local dimension
of the spectral measure is zero on $\II$ and at least one on
$\SI\cup\III$, and asked which set carries the measure
\cite[Remark~1.4(ii)]{LQY}. These results already exclude two of the four sets for $H$.
Indeed, the singular measure $\mu$ is carried by energies admitting
one solution subordinate at both ends \cite[Theorem~2.12(a)]{Dam}.
Uniqueness of the subordinate line at each end excludes $\III$.
Absence of eigenvalues \cite[Theorem~8.1]{LQY} excludes the
countable set $\SI$.

We answer the question about $\mu(\Rest)$ by identifying the
trace limits forced by the subordinate direction. For the other
phases Theorem~\ref{thm:other} distinguishes bounded from
unbounded orbits in $\Rest$ at each fixed phase. An estimate
for the density of states alone would give a conclusion for
almost every phase.

The distinction between a chosen two-sided extension and its
whole hull already appears in S\"ut\H{o}'s survey
\cite[\S\S6.1 and~7.5]{Suto}. Delyon and Peyri\`ere \cite{DP}
studied recurrence of solutions for automatic potentials.
Hof, Knill and Simon \cite{HKS} used long palindromes to obtain
purely singular continuous spectrum for a dense $G_\delta$ set
of phases in several substitution systems, including Thue--Morse.
Damanik, Ghez and Raymond \cite{DGR} gave a criterion for the
absence of decaying half-line solutions along palindromic prefixes.
We use the subordinacy theory of Gilbert and Pearson \cite{GP}
and its discrete version due to Khan and Pearson \cite{KP}.
For related quantitative results see Jitomirskaya and Last
\cite{JL1,JL2}.

\subsection*{How the phase enters the proof}
The two extensions of $x$ share a boundary at $0\mid1$ at every
level. Grouping sites in pairs gives one norm preserved by reflection
on both palindromic and antipalindromic prefixes
(Proposition~\ref{prop:reflect}). At two consecutive levels this
identity forces the trace limits in Proposition~\ref{prop:criterion}.
The two cases differ in how the initial line is selected.

In the other phases every fixed bond eventually lies inside a larger
block. At three interior bonds of a four-block word, one identity
for complementary blocks gives a strict contraction on $\II\cup\III$.
At a return to two successive bands, a comparison of three distant
blocks rules out decay of a solution.

Finally write $h_n=t_n^2-t_{n+1}-2$. At a density point of
$\{E\in\Sigma:\sup_j|t_j(E)|\le M\}$, a comparison of masses
on two nested intervals forces $h_n\to0$. A weighted count of sign intervals
then excludes spectral mass on these orbits.

\begin{center}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}cll@{}}
\toprule
Section & Argument & Result \\
\midrule
\ref{sec:common} & Reflections and trace limits & Proposition~\ref{prop:criterion}, Theorem~\ref{thm:dim}\\
\ref{sec:sym} & Fixed boundary conditions & \ProofPage{sym}{Theorem 1}\\
\ref{sec:anti} & Matching the two half-lines & \ProofPage{anti}{Theorem 2}\\
\ref{sec:other} & Contraction and returns & Proposition~\ref{prop:projection}, Lemma~\ref{lem:returns}\\
\ref{sec:density} & Spectral mass near a trace zero & Proposition~\ref{prop:defectzero}\\
\ref{sec:small} & Counting signs for small $h_n$ & \ProofPage{other}{Theorem 3}\\
\bottomrule
\end{tabular*}
\end{center}
\smallskip
\noindent Numbered citations to \cite{Dam,LQY,Suto} refer to the preprint versions.

\clearpage

\section{Block matrices, reflection and solution growth}\label{sec:common}

Consider two prefixes written in pairs,
\[
              W_2=ab\mid ba,\qquad W_3=ab\mid ba\mid ba\mid ab.
\]
Reversing the order of the pairs exchanges their two types in
$W_2$ and preserves them in $W_3$. The same alternatives occur at
all even and odd levels. Sampling a solution at the ends of the
pairs will allow us to treat both reflections in one norm.

\subsection{Reversal of prefixes and the trace recursion}
Since $x=\zeta(x)$, we have $w_{2j-1}=w_j$ and $w_{2j}=-w_j$.
Thus $w_j=(-1)^{s_2(j-1)}$, where $s_2(r)$ counts the ones in the
binary expansion of $r$. For $0\le j<2^k$, complementing the $k$
binary digits gives
\begin{equation}\label{eq:binary}
 s_2(2^k-1-j)=k-s_2(j),\qquad
 w_{2^k-j}=(-1)^k w_{j+1}.
\end{equation}
Thus the reverse of $W_k$ is $W_k$ for even $k$ and $\overline W_k$
for odd $k$. The same rule holds with the two words interchanged.

This also shows that $x$ has no eventual period $d\ge1$. Otherwise
$w_{2^k-d+1}=w_{2^k+1}=-1$ for all large $k$, whereas
$s_2(2^k-d)=k-s_2(d-1)$ alternates in parity. In particular, the
phases in \eqref{eq:pair} cannot be translates of each other since
they have the same right half.

For $k\ge0$ let $A_k(E)=P_{2^k}(E)$, and let $B_k(E)$ be the transfer
matrix of $\overline W_k$. All these matrices belong to
$\mathrm{SL}(2,\R)$. We suppress the energy argument when it is fixed.
The substitution rule and the order of the transfer product give
\begin{equation}\label{eq:blocks}
 A_{k+1}=B_k A_k,\qquad B_{k+1}=A_k B_k\qquad(k\ge0).
\end{equation}
Thus $\tr A_k=\tr B_k=t_k$ for $k\ge1$. The trace map of
Bovier and Ghez \cite[Eq.~(4.6)]{BG} then reduces to a scalar
recursion \cite[\S4]{Suto}. Computing the initial traces from
\eqref{eq:transfer} gives the standard identities \cite{AP,Bell,LQY}
\begin{equation}\label{eq:rec}
 \begin{gathered}
 t_1=E^2-\lambda^2-2,\qquad
 t_2=t_1^2-2-4\lambda^2=2+(E^2-\lambda^2)^2-4E^2,\\
 t_{k+2}=2+t_k^2(t_{k+1}-2)\qquad(k\ge1).
 \end{gathered}
\end{equation}
Indeed $A_{k+2}=A_kB_k^2A_k$ by \eqref{eq:blocks}. Hence
$t_{k+2}=\tr((t_k A_k-I)(t_k B_k-I))$ by cyclicity and
Cayley--Hamilton, giving the recursion.

We use the spectral description \cite[Eq.~(1.10)]{LQY}
\begin{equation}\label{eq:bands}
 \Sigma=\bigcap_{k\ge1}(\sigma_k\cup\sigma_{k+1}),\qquad
 \sigma_k=\{E\in\R:|t_k(E)|\le2\}.
\end{equation}
In particular, every pair of successive traces at a spectral energy
contains at least one trace of absolute value at most two.

\begin{lemma}[Trace bounds]\label{lem:bands}
For $E\in\Sigma$ one has $E\ne0$ and $t_k(E)\le2$ for $k\ge2$.
The set
\begin{equation}\label{eq:X}
 X=\{E\in\Sigma:t_2(E)=2\}
\end{equation}
is finite. At every $E\in\Sigma\setminus X$,
\begin{equation}\label{eq:kappa}
 \kappa=\frac{E^2-\lambda^2}{2E},\qquad
 D=1-\kappa^2=\frac{2-t_2}{4E^2}>0 .
\end{equation}
\end{lemma}
\begin{proof}
At zero, $t_1(0)=-\lambda^2-2<-2$ and $t_2(0)=2+\lambda^4>2$.
The first pair of bands excludes zero. If $t_2>2$, then
$t_1^2>4+4\lambda^2$, again contradicting \eqref{eq:bands}.
The bound propagates by \eqref{eq:rec}. Finally, $t_2-2$ is a quartic
polynomial, and \eqref{eq:kappa} follows from \eqref{eq:rec}.
\end{proof}

\subsection{Two reflections and an identity at consecutive scales}
For $E\in\Sigma\setminus X$, define
\begin{equation}\label{eq:U}
 U=\mx{0}{1}{1}{0},\qquad
 \UU=\UU(E)=\frac1{\sqrt D}\mx{1}{-\kappa}{\kappa}{-1}.
\end{equation}
The first matrix reverses a bond by exchanging its coordinates.
The second is the normalized difference of the two level-two
matrices, $A_2-B_2=4\lambda E\sqrt D\,\UU$, as direct multiplication
shows. They satisfy
\[
 U^2=\UU^2=I,\qquad \det U=\det\UU=-1,\qquad U\UU=-\UU U.
\]
For convenience, write
\begin{equation}\label{eq:F}
 R_{2n}=U,\qquad R_{2n+1}=\UU,\qquad
 F_k=R_k A_k,\qquad c_k=\tr(F_kR_{k+1})\quad(k\ge1).
\end{equation}
At fixed $E$ the reflection $R_k$ depends only on the parity of $k$.

\begin{lemma}[Consecutive reflected matrices]\label{lem:identity}
For $E\in\Sigma\setminus X$ and $k\ge1$,
\begin{equation}\label{eq:conj}
 R_k A_k R_k=A_k^{-1},\qquad
 R_{k+1} A_k R_{k+1}=B_k^{-1},
\end{equation}
and the same identities hold with $A_k,B_k$ interchanged. Moreover,
$F_k^2=I$, $\det F_k=-1$, $\tr F_k=0$, and
\begin{equation}\label{eq:key}
 \boxed{\ F_{k+1}=R_{k+1}-c_k F_k,\qquad
                       t_{k+1}=2-c_k^2.\ }
\end{equation}
\end{lemma}
\begin{proof}
At level one the matrices are
\[
 A_1=\mx{E^2-\lambda^2-1}{-E-\lambda}{E-\lambda}{-1},\qquad
 B_1=\mx{E^2-\lambda^2-1}{-E+\lambda}{E+\lambda}{-1}.
\]
Conjugation by $U$ interchanges $A_1$ and $B_1^{-1}$.
On the other hand,
\[
 \tr(\UU A_1)=\tr(\UU B_1)
       =\frac{E^2-\lambda^2-2E\kappa}{\sqrt D}=0 .
\]
The two traceless products have determinant $-1$ and hence square to
$I$. This proves \eqref{eq:conj} for $k=1$. At the next level
conjugation of $B_kA_k$ by $R_{k+1}$ gives $A_k^{-1}B_k^{-1}$,
and by $R_{k+2}=R_k$ gives $B_k^{-1}A_k^{-1}$. Exchanging $A,B$
completes the induction. In particular $F_k$ is an involution of
determinant $-1$ and has trace zero.

Put $K=R_{k+1}$. By \eqref{eq:conj} and anticommutation,
\[
 F_{k+1}=KB_k A_k=A_k^{-1}KA_k=-F_k K F_k.
\]
Cayley--Hamilton for $F_k K$, of determinant one, gives
$F_k K+K F_k=c_k I$. Multiply on the right by $F_k$ to get
$F_{k+1}=K-c_kF_k$. Taking the trace after multiplication by $K$
gives $t_{k+1}=2-c_k^2$.
\end{proof}

\subsection{Decay on the common right half-line}
The criterion of \cite[Theorem~1]{DGR} requires palindromic
prefixes with traces bounded on one subsequence and bounded away
from zero on another. For $W_{2n}$ these traces tend to zero on
$\II$ and escape on $\III$ \cite[Lemma~4.5]{LQY}.
Equation~\eqref{eq:key} allows us to use a bounded trace of either parity.

\begin{lemma}\label{lem:atoms}
For every $E\in\Sigma$, a solution of
\begin{equation}\label{eq:right}
 u(j+1)+u(j-1)+V(j)u(j)=Eu(j),\qquad j\ge1,
\end{equation}
that tends to zero at $+\infty$ vanishes identically. In particular,
$H$ and $\HH$ are purely singular continuous, and
$\mu(X)=\mm(X)=0$.
\end{lemma}
\begin{proof}
If $u(j)\to0$, then $A_kv\to0$ for $v=(u(1),u(0))^\T$.
For $E\notin X$ also $F_kv\to0$. Infinitely often
$|t_{k+1}|\le2$ by \eqref{eq:bands}, and then $|c_k|\le2$.
Along these indices
$R_{k+1}v=F_{k+1}v+c_kF_kv\to0$. The two possible reflections
are invertible, so $v=0$.

For $E\in X$ we have $t_2=t_3=2$. Thus $A_2,B_2,B_2A_2$ all
have trace two. If $A_2\ne I$, choose a basis with
$A_2=I+a e_1 e_2^\T$, $a\ne0$, where $e_1,e_2$ are the coordinate
vectors. Then $0=\tr(B_2 A_2)-\tr B_2=a(B_2)_{21}$. Hence both
matrices are upper triangular with diagonal entries one. If
$A_2=I$, simply triangularize $B_2$. At successive four-site
boundaries the second coordinate is constant, and if zero the
first is constant too. Again decay forces $v=0$.

Both operators therefore have no eigenvalues. Since $\Sigma$ has
zero Lebesgue measure \cite{DL,LTWW}, they are purely singular
continuous. In particular the finite set $X$ is null for both measures.
\end{proof}

\subsection{Subordinate solutions}
For a solution at energy $E$ write
\begin{equation}\label{eq:states}
 X_j(v)=\vecu{u(j+1)}{u(j)},\qquad v=X_0(v),\qquad
 \|u\|_N^2=\sum_{j=1}^N|u(j)|^2,\quad
 \|u\|_{-,N}^2=\sum_{j=1-N}^0|u(j)|^2 .
\end{equation}
On the common right half-line $X_j(v)=P_jv$ for $j\ge0$.

\begin{definition}[Subordinate solution]\label{def:sub}
A nonzero solution $u$ is subordinate at $+\infty$ if
$\|u\|_N/\|\widetilde u\|_N\to0$ for every independent solution
$\widetilde u$ of the same recurrence. Comparison solutions need
not satisfy a prescribed boundary condition. At $-\infty$ use
$\|\cdot\|_{-,N}$ instead.
\end{definition}

At each end there is at most one subordinate line, since two
independent solutions give reciprocal ratios. This line has a real
representative by conjugation. Integer cutoffs suffice by linear
interpolation of squared norms.

\subsection{A common norm for the two reflections}
For $E\in\Sigma\setminus X$ define
\begin{equation}\label{eq:Qhat}
 \|z\|_*^2=\|z\|^2+\|\UU z\|^2,\qquad
 Q_M^\pm(v)=\sum_{j=0}^M\|X_{\pm 2j}(v)\|_*^2 .
\end{equation}
Both $U$ and $\UU$ preserve $\|\cdot\|_*$ by anticommutation,
orthogonality of $U$ and $\UU^2=I$. Use $Q_M^-$ only for
solutions defined on the left.

\begin{proposition}[Sampling in pairs]\label{prop:ratio}
For $M\ge1$ at fixed $E\in\Sigma\setminus X$,
\begin{equation}\label{eq:compare}
 Q_M^+(v)\asymp_E\|u\|_{2M}^2,\qquad
 Q_M^-(v)\asymp_E\|u\|_{-,2M}^2 .
\end{equation}
Thus subordinacy at either end implies that the corresponding
ratio of sampled norms tends to zero.
\end{proposition}
\begin{proof}
Replace the star norm by the equivalent Euclidean norm. The
sampled pairs on the right count each site in $[0,2M+1]$ once.
Those on the left count $[-2M,1]$ once. In either case the
recurrence bounds the two extra endpoint values by the nearest
two values inside the interval defining the truncated norm.
\end{proof}

\subsection{Reflection at the ends of pairs}
Let $G_i$ be the transfer matrix of the $i$th pair of $x$.
Then
\begin{equation}\label{eq:Gs}
 G_i\in\{A_1,B_1\},\qquad P_{2j}=G_j\cdots G_1 .
\end{equation}
At level $k$ the sequence of pair types is the word $W_{k-1}$.
Thus the parity in the reversal rule \eqref{eq:binary} shifts by one.

\begin{proposition}[Exact norm identity]\label{prop:reflect}
\ResultBookmark{3}{Proposition \thelemma. Exact norm identity}
For $E\in\Sigma\setminus X$, $k\ge1$ and $M=2^{k-1}$,
\begin{equation}\label{eq:pairreflect}
 P_{2j}F_k=R_k P_{2(M-j)}\quad(0\le j\le M),\qquad
 Q_M^+(F_kv)=Q_M^+(v).
\end{equation}
\end{proposition}
\begin{proof}
For even $k$ the reversed sequence of pairs is complementary,
and $U$ conjugates either pair matrix to the inverse of the other.
For odd $k$ reversal preserves the sequence, and $\UU$ conjugates
each pair matrix to its own inverse. The conjugations follow from
\eqref{eq:conj} at level one. Thus in both cases
$G_jR_k=R_kG_{M+1-j}^{-1}$. Starting with $R_kP_{2M}=F_k$ we get
\[
 G_jR_kP_{2(M+1-j)}=R_kP_{2(M-j)} .
\]
This proves the matrix identity by induction. Taking squared
star norms and summing reverses the order of the same summands.
\end{proof}

\subsection{Subordinate directions and trace limits}\label{sec:criterion}
For independent $v,w$ write $\mathcal N_k=(Q_{2^{k-1}}^+)^{1/2}$
and $r_k=\mathcal N_k(v)/\mathcal N_k(w)$. If $v$ is subordinate
on the right, then $r_k\to0$ by Proposition~\ref{prop:ratio}.
The triangle inequality and Proposition~\ref{prop:reflect} give
$|\beta|\mathcal N_k(w)\le\mathcal N_k(F_kv)+|\alpha|\mathcal N_k(v)$
whenever $F_kv=\alpha v+\beta w$. Thus
\begin{equation}\label{eq:off}
 F_kv=\alpha v+\beta w
 \quad\Longrightarrow\quad
 |\beta|\le(1+|\alpha|)r_k .
\end{equation}
We will use this estimate twice, in the same basis at consecutive
levels.

\begin{proposition}[Subordinate directions and trace limits]\label{prop:criterion}
\ResultBookmark{3}{Proposition \thelemma. Subordinate directions and trace limits}
Let $E\in\Sigma\setminus X$. Suppose a nonzero solution of
\eqref{eq:right} with initial vector $v=(u(1),u(0))^\T$ is
subordinate at $+\infty$. For either sign $s=\pm1$ we have
\begin{equation}\label{eq:criterion}
 \begin{alignedat}{3}
 Uv=sv\quad&\Longrightarrow\quad&
 t_{2n}(E)&\longrightarrow0, &\qquad t_{2n+1}(E)&\longrightarrow-\infty,\\
 \UU(E)v=sv\quad&\Longrightarrow\quad&
 t_{2n}(E)&\longrightarrow-\infty, & t_{2n+1}(E)&\longrightarrow0.
 \end{alignedat}
\end{equation}
Thus $E\in\II$ in the first case and $E\in\III$ in the second.
\end{proposition}
\begin{proof}
Take $k$ even in the first case and odd in the second. Put
$J=R_k$, $K=R_{k+1}$ and $w=Kv$. These are fixed on the chosen
parity. As $Jv=sv$ and $Jw=-sw$, the vectors $v,w$ form a basis
in which $J=\operatorname{diag}(s,-s)$ and $K$ exchanges the two
coordinates. Taking traces and determinants gives
\begin{equation}\label{eq:entries}
 [F_k]_{(v,w)}=\mx{\alpha}{\gamma}{\beta}{-\alpha},\qquad
 t_k=2s\alpha,\qquad c_k=\beta+\gamma,\qquad
 \alpha^2+\beta\gamma=1 .
\end{equation}
By \eqref{eq:key}, $F_{k+1}v=-c_k\alpha v+(1-c_k\beta)w$.
Applying \eqref{eq:off} at the two levels yields
\begin{equation}\label{eq:twoest}
 |\beta|\le(1+|\alpha|)r_k,\qquad
 |1-c_k\beta|\le(1+|c_k\alpha|)r_{k+1}.
\end{equation}

Suppose $c_k$ stays bounded along a subsequence. The identity
$\alpha^2=1-c_k\beta+\beta^2$ gives $|\alpha|\le C(1+|\beta|)$.
The first estimate then yields $|\beta|/(1+|\beta|)\to0$, hence
$\beta\to0$ and $\alpha^2\to1$. The second estimate is now impossible,
as its left side tends to one and its right side to zero. The
surviving coefficient $1$ comes from $Kv=w$ at the next level.

Thus $|c_k|\to\infty$ and $t_{k+1}=2-c_k^2\to-\infty$.
Eventually $|t_{k+2}|\le2$ by \eqref{eq:bands}. It follows that
\[
 0\le t_k^2=\frac{2-t_{k+2}}{2-t_{k+1}}
       \le\frac4{2-t_{k+1}}\longrightarrow0.
\]
This proves both lines of \eqref{eq:criterion} and the type
assertions by \eqref{eq:types}.
\end{proof}

\subsection{Trace estimates and the dimension of the two carriers}
The next result concerns the energy sets themselves. Liu, Qu and
Yao obtained the trace asymptotics \cite[Lemma~4.5]{LQY} and
proved that $\Dimo\II=0$ \cite[p.~8, after Eq.~(1.19)]{LQY}.
We give a common covering argument for both parities. The estimates
will also specify the scales at which to compare neighboring blocks
in Section~\ref{sec:other}.

\begin{localtheorem}[Trace estimates and Hausdorff dimension]\label{thm:dim}
\ResultBookmark{3}{Theorem \thelemma. Trace estimates and Hausdorff dimension}
The type-II and type-III sets satisfy
\[
               \Dimo\II=\Dimo\III=0 .
\]
For $E\in\II$ put $k_n=2n$, and for $E\in\III$ put $k_n=2n+1$.
There is $c(E)>0$ such that, for all sufficiently large $n$,
\begin{equation}\label{eq:rates}
 |t_{k_n}(E)|\le e^{-c(E)2^n},\qquad
 2-t_{k_n+1}(E)\ge 4 e^{2c(E)2^n}.
\end{equation}
\end{localtheorem}
\begin{proof}
Write $a_n=t_{k_n}$ and $\Delta_n=2-t_{k_n+1}$. Eventually
$|a_n|\le2$ and $\Delta_n>4$ by \eqref{eq:types} and
Lemma~\ref{lem:bands}. The recursion gives
\[
 a_n^2=\frac{2-a_{n+1}}{\Delta_n}<1,\qquad
 \Delta_{n+1}=(\Delta_n-2)^2(2-a_{n+1}).
\]
Thus also $|a_{n+1}|<1$, whence
$\Delta_{n+1}/4\ge(\Delta_n/4)^2$. For any sufficiently large $n_0$,
\[
 \frac{\Delta_n}{4}\ge
 \left(\frac{\Delta_{n_0}}{4}\right)^{2^{n-n_0}},\qquad
 |a_n|\le 2/\sqrt{\Delta_n}.
\]
Since $\Delta_{n_0}/4>1$, these are the bounds in \eqref{eq:rates}.

We record a covering estimate also used in Section~\ref{sec:density}.
For $k\ge2$ let $L=2^k$ and impose
$u(j+L)=e^{i\theta}u(j)$ on $W_k$. The resulting Hermitian matrix
$H_L(\theta)$ has eigenvalue $E$ precisely when $e^{i\theta}$ is
a multiplier of $A_k(E)$, or $t_k(E)=2\cos\theta$.
The substitution $u(j)=e^{ij\theta/L}v(j)$ makes $v$ periodic
and puts a factor $e^{\pm i\theta/L}$ on each shift. The matrix
in this representation changes by at most $2|\theta-\theta'|/L$
in norm. Comparing its ordered eigenvalues at $\theta$ and
$\pi/2$ by min--max therefore gives
\begin{equation}\label{eq:banddistance}
 \operatorname{dist}(E,\{t_k=0\})
   \le \frac{2}{L}\arcsin\frac{|t_k(E)|}{2}
   \le \frac{\pi}{L} \qquad(E\in\sigma_k).
\end{equation}

For either parity, \eqref{eq:rates} puts the corresponding trace
set in the countable union over $q,N\ge1$ of
$\bigcap_{n\ge N}\{|t_{k_n}|\le e^{-2^n/q}\}$. For fixed $q,N$
and every $n\ge N$, \eqref{eq:banddistance} covers this intersection
by $2^{k_n}$ intervals of diameter at most $4e^{-2^n/q}/2^{k_n}$.
Their total $s$-cost tends to zero for every $s>0$ since
$k_n\le2n+1$. Countable stability proves the result.
\end{proof}

\section{The symmetric phase}\label{sec:sym}
For $H$ the reflection $\scrR$ commutes with the operator. Its two
eigenspaces give fixed boundary conditions on the common right
half-line. We apply the half-line subordinacy theorem separately
to their spectral measures.

For $s=\pm1$ the map
\[
 U_s\delta_j=(\delta_j+s\delta_{1-j})/\sqrt2,\qquad j\ge1,
\]
is unitary from $\ell^2(\N)$ onto $\ker(\scrR-sI)$. The restriction
$J_s=U_s^*HU_s$ has potential $V$ on $\N$, with the value at
site one changed from $\lambda$ to $\lambda+s$. Indeed
$u(0)=s u(1)$, so the equation at site one is
\[
 u(2)+(\lambda+s)u(1)=Eu(1).
\]
Thus the regular solution has initial vector
$v_s=(1,s)^\T$ in \eqref{eq:right}, and $Uv_s=sv_s$.
Let $\nu_s$ be the first-site measure of $J_s$.
Since $\delta_1=(U_+\delta_1+U_-\delta_1)/\sqrt2$, orthogonality
gives
\begin{equation}\label{eq:average}
                 \mu=\tfrac12(\nu_++\nu_-).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:sym}]
\leavevmode\phantomsection\label{pf:sym}\ResultBookmark{2}{Proof of Theorem 1}%
By Lemma~\ref{lem:atoms} and \eqref{eq:average}, each $\nu_s$
is singular continuous and gives full mass to $\Sigma\setminus X$.
For $\nu_s$-almost every $E$ the regular solution of $J_s$ is
therefore subordinate at $+\infty$ by \cite{GP,KP}, with the
boundary convention of \cite[pp.~172--173]{JL1}. In particular,
if $u_s$ starts at $v_s$, then $\|u_s\|_N/\|u_{-s}\|_N\to0$
for $\nu_s$-almost every $E$. Applying
Proposition~\ref{prop:criterion} to $v_s$ gives \eqref{eq:symlimit}.
The limits are independent of $s$, so the same set has full
$\mu$-measure by \eqref{eq:average}. It lies in $\II$ by
\eqref{eq:types}. Now use \eqref{eq:maximal}.
\end{proof}

\section{The antisymmetric phase}\label{sec:anti}
For $\HH$ the boundary line depends on $E$. We first find a solution
subordinate at both ends for the fixed measure $\mm$, and then
recover its boundary line from the same pairs used in
Proposition~\ref{prop:reflect}. A separate half-line assertion
for each fixed boundary condition would involve a different
measure for each condition.

\begin{lemma}[Matching the two half-lines]\label{lem:match}
Let $E\in\Sigma\setminus X$. For a solution of $\HH u=Eu$ with
initial vector $v$ we have
\begin{equation}\label{eq:left}
 X_{-2j}(v)=\UU P_{2j}\UU v,\qquad Q_M^-(v)=Q_M^+(\UU v).
\end{equation}
If the solution is subordinate at both ends, then $\UU v=\pm v$.
\end{lemma}
\begin{proof}
The $i$th pair to the left of the cut, read from left to right,
is the complement of the reversed $i$th pair on the right.
In particular the four letters about the cut are $ab\mid ab$.
Each of $ab,ba$ is fixed by this operation. The left pair therefore
has the same forward matrix $G_i$ as the right pair. Moving left
uses its inverse, so \eqref{eq:conj} at level one gives
\[
 X_{-2j}(v)=G_j^{-1}\cdots G_1^{-1}v
          =\UU G_j\cdots G_1\UU v=\UU P_{2j}\UU v.
\]
The norm identity follows from \eqref{eq:Qhat}.

If $v$ and $\UU v$ were independent, subordinacy at both ends
and Proposition~\ref{prop:ratio} would force both ratios
\[
 \frac{Q_M^+(v)}{Q_M^+(\UU v)},\qquad
 \frac{Q_M^-(v)}{Q_M^-(\UU v)}
       =\frac{Q_M^+(\UU v)}{Q_M^+(v)}
\]
to tend to zero. They are reciprocals. Thus $v$ is an eigenvector
of the involution $\UU$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:anti}]
\leavevmode\phantomsection\label{pf:anti}\ResultBookmark{2}{Proof of Theorem 2}%
By Lemma~\ref{lem:atoms}, $2\mm$ is singular continuous and gives
no mass to $X$. The whole-line subordinacy theorem
\cite[Theorem~2.12(a)]{Dam} supplies, for $\mm$-almost every $E$,
a single nonzero solution subordinate at both ends. See also
\cite[\S5.11]{Suto} and \cite{JL2,KP}. Its right restriction is
subordinate for \eqref{eq:right}, since every comparison solution
extends uniquely to the left. By Lemma~\ref{lem:match} its initial
line is an eigenline of $\UU(E)$. Proposition~\ref{prop:criterion}
gives \eqref{eq:antilimit}, hence $\mm(\III)=1$. Equation~\eqref{eq:maximal}
extends the conclusion to all scalar spectral measures.
\end{proof}

\section{Phases without a persistent boundary}\label{sec:other}

A bond $s$ lies between sites $s$ and $s+1$. A level-$k$ block
starting at $s$ occupies $s+1,\ldots,s+2^k$. We follow the bonds
at which blocks meet as $k$ increases.

\subsection{Block boundaries and reflection centers}
\begin{lemma}[Persistent boundaries]\label{lem:cuts}
\ResultBookmark{3}{Lemma \thelemma. Persistent boundaries}
Every $\xi\in\Om$ has a unique nested block decomposition with
boundary sets
\begin{equation}\label{eq:cuts}
       C_k(\xi)=d_k+2^k\Z,\qquad C_{k+1}(\xi)\subset C_k(\xi).
\end{equation}
At most one bond $s$ is a boundary at all levels. Such a bond
persists exactly when $S^s\xi$ is $\omega,\wh$ or one of their
complements. Only $\omega,\wh$ have right half $x$.
\end{lemma}
\begin{proof}
In $x$ the aligned pairs $ab,ba$ start at odd sites. Every $aa$
or $bb$ therefore straddles a boundary. Fix such a pair in $\xi$
by minimality. Every window containing it occurs in $x$ with the
alignment fixed by this pair. Thus all aligned pairs are $ab,ba$
and decoding them gives another phase in $\Om$. Iteration proves
\eqref{eq:cuts}. Two persistent bonds would differ by a multiple
of every $2^k$. See also \cite[\S5.6.4]{Que} for general recognition
results.

Translate a persistent bond to zero. Since $\eta=\zeta^2$ preserves
the first and last letters, the adjacent blocks are
\begin{equation}\label{eq:centered}
 \xi_{1-4^n}\cdots\xi_0\mid\xi_1\cdots\xi_{4^n}
       =\eta^n(\xi_0)\mid\eta^n(\xi_1).
\end{equation}
All four pairs occur in $W_3$. Their limits are precisely the four
phases listed above, each with a persistent bond at zero. If the
right half is $x$, then $\xi_2\xi_3=bb$ forces a boundary at zero.
Decoding preserves this right half, so the bond persists and
$\xi_1=a$ leaves the two choices in \eqref{eq:pair}.
\end{proof}

Reflection $j\mapsto h-j$ sends bond $s$ to $h-1-s$ and level
blocks to level blocks by \eqref{eq:binary}. If it preserves the
phase or complements it, uniqueness gives
$2d_k\equiv h-1\pmod{2^k}$ for all $k$. Hence $h=2s+1$ and the
congruence at level $k+1$ gives $s\in C_k$ for every $k$.
Conversely \eqref{eq:centered} gives symmetry or antisymmetry
according as the adjacent letters agree or differ. Thus the phases
in Theorem~\ref{thm:other} are exactly those with $\bigcap_k C_k=\varnothing$.

\subsection{Complementary blocks}
On $\Dopen=\{E:t_2(E)<2\}$ put
\begin{equation}\label{eq:quarter}
 \mathcal J=U\UU,\qquad M_k=A_k+B_k-t_k I,\qquad D_k=A_k-B_k .
\end{equation}
By \eqref{eq:U} we have $\mathcal J^2=-I$ and
$\|v\|_*^2=\|v\|^2+\|\mathcal Jv\|^2$. Thus $\mathcal J$ is a
right-angle rotation in this inner product. The algebraic identities of
Lemma~\ref{lem:identity} hold throughout $\Dopen$, where $E\ne0$
and $D>0$.

\begin{lemma}[Complementary blocks]\label{lem:exchange}
For $E\in\Dopen$ and $k\ge1$,
\begin{equation}\label{eq:exchange}
 \mathcal J A_k=B_k\mathcal J,\quad \mathcal J B_k=A_k\mathcal J,\qquad
 \|M_kv\|_*=\sqrt{2-t_{k+1}}\,\|v\|_* .
\end{equation}
With $h_k=t_k^2-t_{k+1}-2$ one has
\begin{equation}\label{eq:almostrot}
 \max\{\|A_k^{\pm1}\|_*,\|B_k^{\pm1}\|_*\}
 \le\tfrac12\big(\sqrt{4+h_k}+\sqrt{h_k}\big)\le1+\sqrt{h_k}.
\end{equation}
The middle expression equals
$\exp(\operatorname{arsinh}(\sqrt{h_k}/2))\le\exp(\sqrt{h_k}/2)$.
If $|t_k|,|t_{k+1}|\le2$, then $h_k\le4$ and the norms are at most $3$.
\end{lemma}
\begin{proof}
The exchange follows by composing the two conjugations in
\eqref{eq:conj}. By Cayley--Hamilton and \eqref{eq:key},
\[
 M_k=B_k-A_k^{-1}=(A_{k+1}-I)A_k^{-1}=-c_k R_{k+1}R_k .
\]
This proves \eqref{eq:exchange} and gives
$\|t_kI+M_k\|_*^2=t_k^2+c_k^2=4+h_k$.
Also $R_{k+1}D_k R_{k+1}=B_k^{-1}-A_k^{-1}=D_k$ by \eqref{eq:conj}.
Hence $D_k$ is diagonal in the eigenbasis of $R_{k+1}$. Since
$\tr D_k=0$, it is a scalar multiple of this reflection.
The scalar has square
\[
 -\det D_k=-\det(A_k B_k^{-1}-I)=t_k^2-t_{k+1}-2=h_k .
\]
Apply the triangle inequality to $2A_k=t_kI+M_k+D_k$ and
$2B_k=t_kI+M_k-D_k$. Inversion preserves the operator norm for
determinant-one matrices in dimension two.
\end{proof}

\subsection{Contraction of the spectral projection}
Use the states $X_s$ from \eqref{eq:states}. If two complementary
level-$k$ blocks meet at $s$, then for $L=2^k$,
\begin{equation}\label{eq:joint}
 X_{s+L}-X_{s-L}=M_k X_s
\end{equation}
since $B_k-A_k^{-1}=A_k-B_k^{-1}=M_k$. Each level-$(k+2)$ block
has the form
\begin{equation}\label{eq:four}
 \begin{array}{ccccccccc}
 s_0&&s_1&&s_2&&s_3&&s_4\\[-2pt]
 \big|&W&\big|&\overline W&\big|&\overline W&\big|&W&\big|
 \end{array}
 \qquad s_i=s_0+iL ,
\end{equation}
where $W=W_k$ or $\overline W_k$. The junctions $s_1,s_3$ are
complementary at level $k$. The midpoint $s_2$ is complementary
at level $k+1$. Thus \eqref{eq:joint} applies at all three bonds.

\begin{proposition}[Vanishing of the two spectral projections]\label{prop:projection}
\ResultBookmark{3}{Proposition \thelemma. Vanishing of the two spectral projections}
If $\bigcap_{k\ge1}C_k(\xi)=\varnothing$, then
$\id_{\II\cup\III}(H_\xi)=0$.
\end{proposition}
\begin{proof}
By Theorem~\ref{thm:dim}, $\II\cup\III$ is covered by the compact
sets $\mathcal E_q$ of spectral energies satisfying
\begin{equation}\label{eq:uniform}
 2-t_k\ge64,\qquad 2-t_{k+1}\ge16/9
                \quad(k=q,q+2,\ldots),\qquad q\ge2 .
\end{equation}
These sets avoid $X$, where $t_k=2$ for $k\ge2$.
Fix $q$, put $\Pi=\id_{\mathcal E_q}(H_\xi)$ and let
$K=H_\xi|_{\operatorname{ran}\Pi}$. The vectors
\[
 Y_s=\vecu{\Pi\delta_{s+1}}{\Pi\delta_s},\qquad
 \|Y\|_*^2=\|Y\|^2+\|\mathcal J(K)Y\|^2
\]
are uniformly bounded in the indicated norm, since $\mathcal J$ is continuous on
$\mathcal E_q$. This is the norm in \eqref{eq:Qhat} under functional calculus,
since $U$ is orthogonal. The vectors satisfy \eqref{eq:joint} with $K$ in place
of $E$, since
$K\Pi\delta_j=\Pi\delta_{j+1}+\Pi\delta_{j-1}+V_\xi(j)\Pi\delta_j$.
By \eqref{eq:exchange} and the spectral theorem, using
\eqref{eq:uniform} at $k+2$ and $k$,
\[
 \|M_{k+1}(K)Y\|_*\ge8\|Y\|_*,\qquad
 \|M_k(K)Y\|_*\ge\tfrac43\|Y\|_* .
\]
For \eqref{eq:four} write $z_i=\|Y_{s_i}\|_*$ and $a=\max(z_0,z_4)$.
First use \eqref{eq:joint} at $s_2$, then at $s_1,s_3$, to obtain
\begin{equation}\label{eq:contract}
 z_2\le(z_0+z_4)/8\le a/4,\qquad
 \max(z_1,z_3)\le\tfrac34(a+z_2)\le15a/16 .
\end{equation}

Let $Z=\sup_{s\in C_q}\|Y_s\|_*$. Each $s\in C_q$ has a last
level $k$ among $q,q+2,\ldots$ with $s\in C_k$. Hence $s$ is
an interior bond of \eqref{eq:four}, whose ends lie in
$C_{k+2}\subset C_q$. Thus $Z\le15Z/16$, so $Z=0$. Joint cyclicity
of any adjacent pair gives $\Pi=0$. Take the union over $q$.
\end{proof}

A persistent boundary has no last level, so the contraction
does not control the data there.

\subsection{Returns to two consecutive bands}
\begin{lemma}[No decay at returns]\label{lem:returns}
For every $\xi\in\Om$ and $E\in\Sigma\setminus(\II\cup\III)$,
no nonzero solution of $H_\xi u=Eu$ tends to zero at $+\infty$.
In particular there is no eigenvalue at $E$.
\end{lemma}
\begin{proof}
On $X$ the triangular basis in Lemma~\ref{lem:atoms} works at
all level-two boundaries. Decay forces the constant second
coordinate to vanish and then the first coordinate as well.

For $E\notin X$ fix a level $k\ge1$ and put $L=2^k$. For either
level-$k$ word $W$ let $P_i^W$ be its prefix matrix of length $i$.
For real data set
\[
 Q_W(v)=\sum_{i=0,2,\ldots,L-2}\|P_i^W v\|_*^2 .
\]
The sampled pairs from bond $s$ cover $[s,s+L-1]$ once, so
\begin{equation}\label{eq:sample}
 \sum_{j=s}^{s+L-1}|u(j)|^2\le Q_W(X_s)
 \le (1+\|\mathcal J\|^2)\sum_{j=s}^{s+L-1}|u(j)|^2 .
\end{equation}
Every even prefix consists of level-one blocks, so
$P_i^{\overline W}\mathcal J=\mathcal J P_i^W$ by \eqref{eq:exchange}.
Since $v,\mathcal Jv$ are orthogonal with equal lengths,
\begin{equation}\label{eq:massid}
 Q_W(v)+Q_{\overline W}(v)=Q_W(v)+Q_W(\mathcal Jv)
                         =\tau_k\|v\|_*^2 ,
\end{equation}
where $\tau_k$ is the trace of either form in the star inner product.
For three successive blocks $W,W,\overline W$ with inputs
$v_0,v_1,v_2$, Cayley--Hamilton gives $v_2=t_kv_1-v_0$.
Hence $Q_W(v_2)\le(1+t_k^2)(Q_W(v_0)+Q_W(v_1))$, so
\begin{equation}\label{eq:tail}
 Q_W(v_0)+Q_W(v_1)+Q_{\overline W}(v_2)
 \ge\frac{\tau_k}{1+t_k^2}\|v_2\|_*^2.
\end{equation}
We will use the full sum in Section~\ref{sec:density}.
Here we need the same argument at a single even offset $i$.
In \eqref{eq:massid} and \eqref{eq:tail} replace each $Q_W$ by
$\|P_i^W\,\cdot\,\|_*^2$ and $\tau_k$ by the trace $\tau_{k,i}$
of this one summand.

Take a real solution with $u(0)\ne0$ after translation.
Use the infinitely many $k$ with $|t_k|,|t_{k+1}|\le2$ from
\eqref{eq:returns}. Number the blocks so that the sampling interval
of block zero contains $0$. Denote its input by $v_*$ and choose
the even offset $i$ whose pair contains $u(0)$. At this single
offset \eqref{eq:massid} gives $|u(0)|^2\le\tau_{k,i}\|v_*\|_*^2$.

Blocks $2,\ldots,8$ contain a complete level-$(k+2)$ block.
Its last three blocks are $W,W,\overline W$ for a suitable $W$.
The inverse bounds in Lemma~\ref{lem:exchange} give
$\|v_2\|_*\ge3^{-8}\|v_*\|_*$. Thus \eqref{eq:tail} at the same
offset bounds the sum of three squared pair norms from below by
$|u(0)|^2/(5\cdot3^{16})$. The sampling interval of block zero starts at $s\ge1-L$.
All three pairs lie to the right of $L$ since the first selected
block starts no earlier than $s+2L$.
This rules out decay, also for complex solutions by taking a
nonzero real or imaginary part.
\end{proof}

For phases without a persistent boundary we have excluded
$\II\cup\III$ and all eigenvalues. It remains to exclude spectral
mass on $\Bounded$. The next two sections apply to every phase.

\section{Bounded traces and density points}\label{sec:density}

Fix $\xi$ and write $m=m_\xi$. At almost every point of $\Bounded$
for this measure we show that the error in the recursion
$t_{n+1}=t_n^2-2$ tends to zero. Section~\ref{sec:small} then
excludes such points using the sign interval estimate below.
Lemma~\ref{lem:cellmass} bounds the mass of a prescribed sequence
of trace signs. For Proposition~\ref{prop:defectzero} we compare
two intervals near a fixed energy. A defect bounded
away from zero creates a smaller interval where a trace exceeds
the prescribed bound. The key is that this interval retains a
fixed fraction of the mass of the larger one.

\subsection{The defect and the sign intervals}
Set $g_n=2-t_n$ and recall $h_n=t_n^2-t_{n+1}-2$. By \eqref{eq:rec},
\begin{equation}\label{eq:defect}
\begin{gathered}
 h_1=4\lambda^2,\qquad h_{n+1}=g_{n+1}h_n,\qquad
 g_{n+2}=t_n^2g_{n+1}\quad(n\ge1),\\
 g_{n+1}=g_n(4+h_{n-1}-g_n)\qquad(n\ge2).
\end{gathered}
\end{equation}
We work on $\Dopen=\{E:t_2(E)<2\}$, which contains $\Sigma\setminus X$.
On $X\cup\SI$ the traces are eventually equal to two, so all these
energies satisfy \eqref{eq:returns}. The set is countable, hence
$m(X\cup\SI)=0$ by Lemma~\ref{lem:returns}. On the remaining
spectrum $g_n>0$ for $n\ge2$ and $h_n>0$ for $n\ge1$.

A sign interval of depth $n$ is a component of $\Dopen$ after
removing all zeros of $t_1,\ldots,t_n$. Write
$I_r(E)=(E-r,E+r)$.
\begin{lemma}[Signs and band lengths]\label{lem:signcells}
Each choice of the signs of $E,t_1,\ldots,t_n$ determines one
sign interval of depth $n$. It contains a unique zero of $t_{n+1}$.
For $n\ge2$ the intersection of this interval with $\Sigma$ is
covered by three intervals of length $2\pi\,2^{-n}$.
\end{lemma}
\begin{proof}
On each of the two components of $\Dopen$, one on each side of
zero, $t_1$ is strictly monotone with one zero. At depth $n$,
one endpoint of each interval is a new zero of $t_n$, where
$h_n>0$ by \eqref{eq:defect} and $t_{n+1}=-2-h_n$. At the
other endpoint, an earlier zero or a boundary of $\Dopen$,
$t_{n+1}=2$. Each of the $2^{n+1}$ intervals therefore contains
a zero. Degree $2^{n+1}$ forces uniqueness and simplicity,
completing the induction.

By \eqref{eq:banddistance} every
point of $\sigma_j$ lies within $\pi\,2^{-j}$ of a zero of $t_j$
for $j\ge2$. Apply this for $j=n,n+1$ using \eqref{eq:bands}.
The root is either the one inside the interval or separated from
the point by one of its two endpoints. These three centers suffice.
\end{proof}

\begin{lemma}[Spectral mass of a sign interval]\label{lem:cellmass}
For a compact $F\subset\Dopen$, a depth-$n$ sign interval $I$
with $n\ge2$, and $a\ge0$,
\begin{equation}\label{eq:cellmass}
 m\left(I\cap F\cap\left\{\sum_{j=1}^n\sqrt{h_j}\le a\right\}\right)
       \le C_F\,2^{-n}\exp(2a).
\end{equation}
The constant is independent of $\xi,n,I$ and $a$.
\end{lemma}
\begin{proof}
Choose a spectral point $E$ of this set and put $L=2^n$.
Every word of length at most $L$ splits into maximal aligned
blocks, at most two per level since each parent crosses an end.
Each level-$j$ block for $j\ge1$ costs at most $\sqrt{h_j}/2$
in log norm by Lemma~\ref{lem:exchange}. Thus the entire transfer
and its inverse have norm at most $T=C_F e^a$, including the
one-letter factors and the change of norm.

For a unit vector $u$ in the spectral subspace of $I_{3\pi/L}(E)$
write $X_j=(u(j+1),u(j))^\T$ and $f=(H_\xi-E)u$. Let $P_j^\xi$
transfer from bond zero to $j$ at $E$. Backward iteration gives
\[
 X_0=(P_j^\xi)^{-1}X_j-\sum_{i=1}^j (P_i^\xi)^{-1}e_1 f(i),
 \qquad e_1=(1,0)^\T .
\]
Thus by Cauchy--Schwarz
\[
 \|X_0\|\le T(\|X_j\|+\sqrt L\,\|f\|)\quad(1\le j\le L).
\]
Since $\sum_j\|X_j\|^2=2$ and $\|f\|\le3\pi/L$, averaging gives
$\|X_0\|\le CT/\sqrt L$. Taking the supremum in each coordinate
bounds $m(I_{3\pi/L}(E))$ by $CT^2/L$. One such center in each
nonempty piece of the preceding cover proves \eqref{eq:cellmass}.
\end{proof}

\subsection{Solution norms and truncation}
Fix $E\in\Bounded_M\cap\Dopen$, where
$\Bounded_M=\{E\in\Sigma:\sup_{j\ge1}|t_j(E)|\le M\}$ and $M\ge3$.
All full block matrices and inverses are bounded by \eqref{eq:almostrot}.
Constants may depend on $E,M$.

On a word $w$ of length $l$ denote the prefix transfers by $P_j$,
the full transfer by $P^w$, and the map from $X_0$ to the homogeneous
solution on sites $1,\ldots,l$ by $G_w$. Write
\[
 B(w)=G_w^\T G_w,\qquad T(w)=\tr B(w),\qquad
 B(uv)=B(u)+(P^u)^\T B(v)P^u .
\]
Let $Q=\tau_n$ be the common trace in \eqref{eq:massid}.
In particular $Q\ge2^n$, since each of the $2^{n-1}$ sampled
transfers has determinant one and hence squared singular values
with sum at least two. The quadratic form inequalities below
also hold for complex initial data by taking real and imaginary parts.

\begin{lemma}[Growth of solution norms]\label{lem:gramgrow}
For either level-$n$ block, $T(w)\le C Q$.
For either level-$(n+K)$ block,
\begin{equation}\label{eq:gramgrow}
                     B(w)\ge c K Q I\qquad(K\ge2).
\end{equation}
\end{lemma}
\begin{proof}
The first bound follows from \eqref{eq:sample}--\eqref{eq:massid},
adding the last site by the full transfer bound.
For $K=2$ the last three subblocks have the form
$W,W,\overline W$. The right side of \eqref{eq:tail} is at least
$cQ\|X_0\|^2$ since reaching $v_2$ costs three full transfers.
The left side is bounded by $C\|G_wX_0\|^2$ since all these
samples lie in $w$. For $K>2$ take the first level-$(n+2)$
block and the ones starting after $2^{n+j}$ sites, $2\le j<K$.
These $K-1$ blocks are disjoint. Each starting state is obtained
from $X_0$ through at most one full block, whose inverse is
uniformly bounded. Adding the lower bounds gives \eqref{eq:gramgrow}.
\end{proof}

We use the same construction twice to truncate a solution.
Let $f$ be the residual $(H_\xi-E)u$ on $w$ and $e_1=(1,0)^\T$. Then
\begin{equation}\label{eq:forcing}
 X_j=P_j(X_0+L_j f),\qquad
 L_j f=\sum_{i=1}^j P_i^{-1} e_1 f_i .
\end{equation}
With $J_0=\mx0{-1}10$, $P_i^{-1}e_1=-J_0P_{i-1}^\T e_1$,
so $L_l=-J_0G_w^\T$ and $\|L_j\|\le\sqrt{T(w)}$.
Taking first coordinates in \eqref{eq:forcing} at $j=0,\ldots,l-1$
and summing squares gives
\[
              \|u|_w-G_wX_0\|\le T(w)\|f\|.
\]
If $B(w)\ge b I$, one can prescribe $L_l f=y$ at cost
$\|f\|\le\|y\|/\sqrt b$ by taking $f=L_l^\T(L_lL_l^\T)^{-1}y$.
For prescribed states $v_0,v_l$ choose $y=(P^w)^{-1}v_l-v_0$.
Thus when $(P^w)^{-1}$ is bounded, any two bounded end states
can be joined with residual norm $O(b^{-1/2})$. If also $T(w)=O(b)$,
the resulting vector has norm $O(\sqrt b)$ on $w$.

\subsection{Finding a trace above a prescribed bound}
Consider levels $n$ with $h_{n+1}(E)\ge\delta>0$. Constants
may now depend on $\delta$.
\begin{lemma}[A nearby trace zero]\label{lem:hole}
For the selected levels $n$ there exist constants $a>b>0$ and
a fixed integer $d_*$ such that, for all sufficiently large $n$,
one can find $E'$ satisfying
\begin{equation}\label{eq:hole}
     t_{n+d_*}(E')=0,\qquad
     I_{b/Q}(E')\subset I_{a/Q}(E)\setminus\Bounded_M .
\end{equation}
Here $a$ can be prescribed sufficiently small, with $b,d_*$ then
depending on $a$.
\end{lemma}
\begin{proof}
\emph{Stability.}
For $Y_j=P_j(E)^{-1}P_j(E+s)$ the recurrence gives
\[
 Y_j=(I+s P_j(E)^{-1}e_1 e_1^\T P_{j-1}(E))Y_{j-1}.
\]
The coefficient of $s$ has norm $\|e_1^\T P_{j-1}(E)\|^2$, so
\begin{equation}\label{eq:prefixcontrol}
       \max_j\|Y_j-I\|\le \exp(|s|T(w))-1 .
\end{equation}
For $|s|\le a/Q$ this is $O(a)$ on levels $n$ through $n+2$
by concatenation. Thus $T(w)\le C Q$ persists there and
$\|G_w(E+s)-G_w(E)\|\le Ca\sqrt Q$. Taking $a$ small preserves
$B(w)\ge cQI$ at level $n+2$ and $h_{n+1}\ge\delta/2$.
Using \eqref{eq:prefixcontrol} at each new base point bounds
derivatives of the full level-$n$ matrices by $CQ$.
Products give derivative bounds $C_d Q$ on traces of levels
$n$ through $n+d$ for fixed $d$.

\emph{A sign interval.}
Split $W_{n+K+2}$ into four level-$(n+K)$ blocks. Join zero to
$e_1$ on the first, propagate homogeneously on the second, return
to zero on the third and stay zero on the fourth.
By \eqref{eq:gramgrow} and \eqref{eq:forcing} the residual has
norm at most $C/\sqrt{KQ}$ while the second block alone gives
norm at least $c\sqrt{KQ}$. Both end states vanish, so the twist
$\pi/2$ is admissible. The spectral theorem yields a zero of
$t_{n+K+2}$ within $C'/(KQ)$ of $E$.
Fix $K$ with $C'/K<a/2$ and repeat for $K+1$. The two distinct
zeros enclose a full sign interval of depth $r=n+K+3$ inside
$I_{a/(2Q)}(E)\subset\Dopen$ for large $n$.

\emph{A negative run.}
Prescribe the next $l$ signs to be negative and take the interior
zero $E'$ of $t_{r+l+1}$ by Lemma~\ref{lem:signcells}.
Suppose $|t_i(E')|\le M+1$ for $n\le i\le r+l$. Since
$g_{r+1}>2$, iterating \eqref{eq:defect} backwards gives
$g_i\ge2(M+1)^{-2(r+1-i)}$ for $n+2\le i\le r$.
Thus $h_r\ge c_0>0$ independently of $l$ since $r-n$ is fixed.
But $2^l c_0\le h_{r+l}=t_{r+l}^2-2\le(M+1)^2$ fails for fixed
large $l$. Some trace exceeds $M+1$ in modulus. The derivative
bound with $d_*=r+l+1-n$ gives \eqref{eq:hole} for small $b<a/2$.
\end{proof}

\subsection{Mass comparison at a fixed phase}
\begin{proposition}[Defect on bounded orbits]\label{prop:defectzero}
\ResultBookmark{3}{Proposition \thelemma. Defect on bounded orbits}
For every $\xi\in\Om$, one has $h_n(E)\to0$ for $m_\xi$-almost
every $E\in\Bounded$.
\end{proposition}
\begin{proof}
We show that the point $E$ above, if selected infinitely often,
cannot be an $m$-density point of $\Bounded_M$. At each selected
level use $E'$ from \eqref{eq:hole}. Let $w$ be the level-$(n+2)$
block starting at $s\le0<s+|w|$, and $P(z)$ its transfer from
bond $s$ to bond zero. Although $L=\|P(E)\|$ depends on the
position of the origin, \eqref{eq:prefixcontrol} gives
$\|P(E')\|\asymp L$.

For $z=E,E'$ the preceding stability bounds give
$T(w)\le CQ$ and $B(w)\ge cQI$. With $f=(H_\xi-z)u$,
the solution estimate after \eqref{eq:forcing} gives
$\sqrt{cQ}\|X_s\|\le\|u\|+CQ\|f\|$. Propagating to zero yields
\begin{equation}\label{eq:locala}
 \|X_0(u)\|\le C L\big(Q^{-1/2}\|u\|+Q^{1/2}\|f\|\big).
\end{equation}
At $z=E$, applying this to unit vectors in the spectral subspace
of $I_{a/Q}(E)$ gives
\begin{equation}\label{eq:outermass}
                   m(I_{a/Q}(E))\le C L^2/Q .
\end{equation}

At $E'$ both level-$p$ matrices are the identity for
$p=n+d_*+2$ by \eqref{eq:blocks} and Cayley--Hamilton at
the trace zero. Indeed $A_{p-2}^2=B_{p-2}^2=-I$ yields
$A_p=A_{p-2}B_{p-2}^2 A_{p-2}=I$ and similarly for $B_p$.
On every such block $c QI\le B\le C QI$
by concatenation of a fixed number of level-$(n+2)$ blocks.
On $R$ consecutive level-$p$ blocks the bounds thus become
$cRQI\le B\le CRQI$, since each block starts with the same
homogeneous data.

Solve homogeneously on the level-$p$ block containing $w$, taking
a unit input at $s$ maximizing $\|P(E')X_s\|$. Its outer states
are bounded since reaching either end uses a fixed number of
full blocks. On each side use \eqref{eq:forcing} on the entire string of
$R$ level-$p$ blocks to join the outer state to zero. Each string
has identity transfer, so the residual bound is uniform in $R$.
The states agree at the two junctions. Extending by zero gives
\[
 \|X_0(u)\|\ge cL,\qquad \|u\|\le C\sqrt{RQ},\qquad
 \|(H_\xi-E')u\|\le C/\sqrt{RQ}.
\]
Let $\Pi=\id_{I_{b/Q}(E')}(H_\xi)$. The spectral theorem gives
$\|(I-\Pi)u\|\le(Q/b)\|(H_\xi-E')u\|$, so \eqref{eq:locala}
at $E'$ gives $\|X_0((I-\Pi)u)\|\le C_bL/\sqrt R$.
For fixed large $R$,
\[
 cL/2\le\|X_0(\Pi u)\|\le\sqrt{2m(I_{b/Q}(E'))}\,\|u\|.
\]
Hence the same position factor $L^2/Q$ occurs in both bounds and
\begin{equation}\label{eq:holemass}
             m(I_{b/Q}(E'))\ge c' L^2/Q\ge c'' m(I_{a/Q}(E)).
\end{equation}
The smaller interval misses $\Bounded_M$, even though its center
is itself a trace zero. Since $Q\to\infty$, differentiation of measures
excludes such points up to an $m$-null set. Indeed the mass
fraction of $\Bounded_M$ in $I_{a/Q}(E)$ is at most $1-c''$
along an infinite sequence of shrinking radii. Taking the union over
integer $M\ge3$ and $\delta=1/j$, $j\ge1$, proves the assertion.
\end{proof}

\section{Orbits with vanishing defect}\label{sec:small}

Fix $\xi$ and write $m=m_\xi$. We compare the defect along each
orbit with a martingale on finite sign strings.
\begin{proposition}[Zero mass of orbits with vanishing defect]\label{prop:small}
\ResultBookmark{2}{Proposition \thelemma. Zero mass of orbits with vanishing defect}
For every $\xi\in\Om$,
\[
             m_\xi\big(\{E\in\Sigma:h_n(E)\to0\}\big)=0.
\]
\end{proposition}

The factor $2^{-n}$ in \eqref{eq:cellmass} gives a natural
counting law on sign strings. Its exponential correction must also
be controlled, since convergence $h_j\to0$ alone gives no rate.
We group signs between successive negative traces. On each such
group the change in $-\log h_j$ is approximated by a sum for the
free recursion. Averaging over the unknown future turns these
sums into a martingale. The concavity of the square root will
control both the approximation error and the mass correction.

\subsection{Comparison with the free recursion}
Take $E\in\Sigma\setminus(X\cup\SI)$ and put
$\epsilon_j=\operatorname{sgn}t_j(E)$. There are infinitely many
negative signs. Otherwise eventually $0<g_j<2$ and
$g_{j+1}>2g_j$ by \eqref{eq:defect}, a contradiction.
On $[0,1]$ put
\[
 T(x)=1-|2x-1|,\quad \phi_+(x)=x/2,\quad \phi_-(x)=1-x/2,
 \qquad G(x)=2-2\cos(\pi x).
\]
The inverse branches of $T$ give the coordinates
\[
 \theta_j=\lim_{r\to\infty}
       \phi_{\epsilon_j}\circ\cdots\circ\phi_{\epsilon_r}(0).
\]
The limit exists by contraction, $T\theta_j=\theta_{j+1}$ and
$G(Tx)=G(x)(4-G(x))$. Infinitely many negative signs ensure
$0<\theta_j<1$ and $\theta_j>1/2$ exactly when $t_j<0$.
Write $f(x)=\log G(x)$ for $0<x\le1$.

\begin{lemma}[Logarithmic comparison]\label{lem:logcompare}
If $h_{j-1}\le1$ for all $j\ge j_0\ge2$, then for each such $j$,
\begin{equation}\label{eq:logcompare}
                    |\log g_j-f(\theta_j)|\le C h_{j-1}^{1/4}.
\end{equation}
\end{lemma}
\begin{proof}
Put $z_j=\min(g_j,4)$ and $y_j=G^{-1}(z_j)$.
By \eqref{eq:defect}, $g_j\le4+h_{j-1}$, $h_j\le5h_{j-1}$ and
\[
 |z_{j+1}-z_j(4-z_j)|\le5h_{j-1}.
\]
Indeed if $g_j>4$ then $g_{j+1}\le5h_{j-1}$, and otherwise
clipping $g_{j+1}$ only decreases the error. Since $G^{-1}$ is
$1/2$-H\"older and $y_j,\theta_j$ are on the same branch,
\[
 |y_j-\theta_j|\le C\sqrt{h_{j-1}}+\tfrac12|y_{j+1}-\theta_{j+1}|.
\]
Use $\sqrt{h_{j-1}}\le h_{j-1}^{1/4}$ and iterate, noting that
$5^{1/4}/2<1$. This gives $|y_j-\theta_j|\le C h_{j-1}^{1/4}$
and hence $|g_j-G(\theta_j)|\le C' h_{j-1}^{1/4}$.

For $t_j<0$ both arguments are at least two, so the logarithmic
bound follows. Suppose that $j$ starts a run of $r$ positive
signs followed by a negative sign. For $j\le i<j+r$ the factors
$4+h_{i-1}-g_i$ and $4-G(\theta_i)$ are at least two. Subtracting
the logarithms of the two recursions therefore gives
\[
 |\log g_i-f(\theta_i)|\le
 |\log g_{i+1}-f(\theta_{i+1})|+C h_{i-1}^{1/4}.
\]
On this run $g_{i+1}\ge2g_i$. For $1\le s\le r$, we bound
the preceding factors backwards from $g_{j+s-1}<2$ to obtain
\begin{equation}\label{eq:run}
 h_{j+s-1}=h_{j-1}\prod_{i=j}^{j+s-1}g_i
 \le h_{j-1}\,2^{s-s(s-1)/2}\qquad(0\le s\le r).
\end{equation}
The fourth roots of the coefficients on the right are summable
in $s$. Summing back from the negative sign proves
\eqref{eq:logcompare}.
\end{proof}

Starting at any $n_0\ge j_0$ with $t_{n_0}<0$, list the negative
signs at $n_0,n_1,\ldots$ and put
\[
 K_{i+1}=n_{i+1}-n_i-1,\qquad V_i=-\log h_{n_i-1}.
\]
The negative sign multiplies the defect by at most five.
Applying \eqref{eq:run} to the following $K_{i+1}$ positive signs yields
\begin{equation}\label{eq:gapgrowth}
 V_{i+1}\ge V_i+cK_{i+1}^2-C,\qquad
 \sum_{j=n_i}^{n_{i+1}-1} h_{j-1}^{\,\alpha}
       \le C e^{-\alpha V_i}\quad(\alpha=1/4,1/2).
\end{equation}

\subsection{Counting sign strings by a martingale}
Fix the signs up to and including $t_{n_0}<0$. On an auxiliary
probability space choose independent gaps $K_i$ with
\[
             \Prob(K_i=k)=2^{-k-1}\qquad(k=0,1,\ldots).
\]
Specifying the first $l$ gaps has probability $2^{-(n_l-n_0)}$.
This reproduces the length factor in \eqref{eq:cellmass} after
the fixed prefix. This law is used only for counting. The trace signs under $m$
need satisfy no independence assumption.

For a gap of length $k$ ending at a negative sign with coordinate
$x\in[1/2,1]$, the coordinate at the preceding negative sign is
$\psi_k(x)=1-x/2^{k+1}$. The sum of the free logarithms, including
the starting sign and omitting the final one, is
\[
              u_k(x)=f(\psi_k(x))+\sum_{r=1}^k f(x/2^r).
\]
Since $f(y)=2\log y+O(1)$ and $|f'(y)|\le C/y$, uniformly in $x$,
\begin{equation}\label{eq:gapsum}
 u_k(x)=-(\log 2)k^2+O(k+1),\qquad |u_k'(x)|\le C(k+1).
\end{equation}
Let $\Theta$ be uniform on $[1/2,1]$ and independent of a gap $K$.
The intervals $\psi_k([1/2,1])$ partition $[1/2,1]$ up to endpoints
and have relative lengths $2^{-k-1}$. Thus $\psi_K(\Theta)$ is
again uniform on $[1/2,1]$. Since $\Prob(K\ge r)=2^{-r}$,
\[
 \Expct u_K(\Theta)
 =2\int_{1/2}^1 f(x)\,dx+
      2\sum_{r\ge1}\int_{2^{-r-1}}^{2^{-r}} f(y)\,dy
 =2\int_0^1 f(y)\,dy=0.
\]
The last equality follows by taking logarithms in
$G(y/2)G(1-y/2)=G(y)$ and integrating. The singularity is integrable.

The coordinate at the last negative sign depends on the entire
future. To use only the known gaps, we average over this coordinate.
Define functions on $[1/2,1]$ recursively by
\[
 \Phi_0=0,\qquad
 \Phi_{i+1}(x)=\Phi_i(\psi_{K_{i+1}}(x))+u_{K_{i+1}}(x).
\]
Put
\[
 \mathcal M_i=2\int_{1/2}^1\Phi_i(x)\,dx,\qquad
 L_i=1+\sum_{j=1}^i2^{-(i-j)}(1+K_j).
\]
Denote expectation given the first $i$ gaps by $\Expct_i$.
For an independent uniform $\Theta$ as above, the two averaging
identities give
\[
 \Expct_i\mathcal M_{i+1}
 =\Expct_i\Phi_i(\psi_{K_{i+1}}(\Theta))+
   \Expct_i u_{K_{i+1}}(\Theta)=\mathcal M_i .
\]
All terms are integrable by \eqref{eq:gapsum}. Each $\psi_k$
has Lipschitz constant at most $1/2$, so
$\operatorname{Lip}(\Phi_i)\le C L_i$. In particular,
\begin{equation}\label{eq:martstep}
 |\Phi_i(x)-\mathcal M_i|\le C L_i,\qquad
 \mathcal M_{i+1}-\mathcal M_i
       \le C(1+L_i)-cK_{i+1}^2 .
\end{equation}
For the second inequality, substitute the first one in the
recursion for $\Phi_{i+1}$ and use \eqref{eq:gapsum}.

\subsection{Controlling the comparison error}
Fix a compact set $F\subset\Dopen$ and the signs of
$E,t_1,\ldots,t_{n_0}$ with $n_0\ge2$ and $t_{n_0}<0$.
For a large absolute threshold $H_0$ and an integer $p$, let $S$
consist of the energies in $F\cap\Sigma$ outside $X\cup\SI$ with
this prefix and
\[
 p\le V_0<p+1,\qquad h_{j-1}\le e^{-H_0}\ (j\ge n_0),
                      \qquad h_j\to0 .
\]
For $E\in S$ set
\[
 Z_i=V_i+\Phi_i(\theta_{n_i}),\qquad
 a_i=2\sum_{j=n_0}^{n_i-1}\sqrt{h_{j-1}}.
\]
The terms in $Z_i$ have opposite increments up to the error in
\eqref{eq:logcompare}. Indeed
$\Phi_i(\theta_{n_i})=\sum_{j=n_0}^{n_i-1} f(\theta_j)$, so
$h_j=g_jh_{j-1}$ and \eqref{eq:gapgrowth} give
\begin{equation}\label{eq:orbiterror}
 |Z_{i+1}-Z_i|+(a_{i+1}-a_i)\le C e^{-V_i/4}.
\end{equation}
Also $K_j^2\le C(V_i+i-j+1)$ for $1\le j\le i$ by summing
\eqref{eq:gapgrowth} from $j-1$ to $i-1$. Thus by \eqref{eq:martstep}
\begin{equation}\label{eq:lipcontrol}
 |Z_i-\mathcal M_i-V_i|\le C L_i\le C'\sqrt{V_i}.
\end{equation}

The errors in \eqref{eq:orbiterror} need not have a summable
upper bound. To control them one step at a time, distribute the weight
$e^{a_i}$ between the two integers bracketing $Z_i$ by linear
interpolation. For each prefix of $i$ gaps form the upper bounds
\[
 \chi(x)=(1-|x|)_+,\qquad
 \mathcal W_i(q)=\sup_E e^{a_i(E)}\chi(q-Z_i(E))\qquad(q\in\Z),
\]
where the supremum is over $E\in S$ with this prefix and is zero
for the empty set. These weights depend only on the known gaps.
They have finite support by \eqref{eq:orbiterror} and $Z_0=V_0$.
Write $w_i(q)=q-\mathcal M_i$.

\begin{lemma}[Weighted estimate]\label{lem:weighted}
For $H_0$ sufficiently large,
\begin{equation}\label{eq:weighted}
 \Expct\sum_{q\in\Z}\mathcal W_i(q)\sqrt{(w_i(q))_+}
                     \le 2\sqrt{p+1}\qquad(i\ge0)
\end{equation}
whenever $S$ is nonempty.
\end{lemma}
\begin{proof}
Fix the first $i$ gaps. Only integers $q$ within two of the support
of $\mathcal W_i$ can contribute at the next step by
\eqref{eq:orbiterror}. For such a $q$ there is an energy with
$|q-Z_i|\le3$. For every such energy \eqref{eq:lipcontrol} gives
\[
           V_i/2\le w:=w_i(q)\le 2V_i,\qquad L_i\le C\sqrt w .
\]
For every next gap we have
\begin{equation}\label{eq:tracking}
 \mathcal W_{i+1}(q)\le\mathcal W_i(q)+
           C e^{-w/8}\sum_{|r-q|\le2}\mathcal W_i(r).
\end{equation}
Indeed an energy contributing at $q$ has $|q-Z_i|\le2$.
By \eqref{eq:orbiterror} and the Lipschitz bound for $\chi$, its
contribution increases by at most $C e^{-w/8}e^{a_i}$. The sum on
the right dominates $e^{a_i}$ since the interpolation weights sum
to one. Take the supremum over the smaller set of continuations.

The next gap is sampled from the full geometric law, even when
a gap has no continuation in $S$. Thus $X'=w_{i+1}(q)$ has
conditional mean $w$. By
\eqref{eq:martstep},
\[
 X'\ge w-C(1+\sqrt w)+cK_{i+1}^2\ge w/2 .
\]
In particular $X'\ge2w$ when $K_{i+1}\ge C_1\sqrt w$, an event of
conditional probability at least $c_2 e^{-C_2\sqrt w}$. Thus
\[
 \Expct_i\sqrt{X'}
 =\sqrt w-\frac{\Expct_i(\sqrt{X'}-\sqrt w)^2}{2\sqrt w}
 \le \sqrt w(1-c_3 e^{-C_2\sqrt w}).
\]
Multiply \eqref{eq:tracking} by $\sqrt{X'}$, take conditional
expectations and sum over $q$. In the error sum, each $r$ occurs
at most five times and $|w_i(q)-w_i(r)|\le2$. Hence the coefficient
of $\mathcal W_i(r)\sqrt{w_i(r)}$ for $r$ in the support is bounded by
\[
      1-c_3 e^{-C_2\sqrt{w_i(r)}}+ C_4 e^{-w_i(r)/8}\le1
\]
for large $H_0$. Iteration proves \eqref{eq:weighted}, since only
$p,p+1$ can contribute initially, each with weight at most one.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:small}]
\leavevmode\phantomsection\ResultBookmark{3}{Proof of Proposition 6.1}%
Within each prefix of $i$ gaps, group the energies of $S$ by the
nearest integer $q$ to $Z_i$ (round ties up). On each group
$e^{a_i}\le2\mathcal W_i(q)$ and $V_i\le2w_i(q)$.
The group lies in one depth-$n_i$ sign interval, and
\[
  2\sum_{j=1}^{n_i}\sqrt{h_j}\le C_{n_0}+a_i
\]
by compactness for the initial segment and the tail bound for the
last two terms. By \eqref{eq:cellmass} its mass is at most
$C2^{-n_i}\mathcal W_i(q)$. Summing over $q$ and all gap prefixes,
using their probabilities $2^{-(n_i-n_0)}$, gives
\[
 \int_S\sqrt{V_i}\,dm
 \le C\Expct\sum_q\mathcal W_i(q)\sqrt{(w_i(q))_+}
 \le C'\sqrt{p+1}.
\]
Since $V_i\to\infty$ on $S$, Fatou's lemma gives $m(S)=0$.
Every orbit with vanishing defect outside $X\cup\SI$ has arbitrarily
late negative signs. Exhaust $\Dopen$ by compact sets and take the
countable union over the prefix, $n_0$ and $p$. This proves the
claim since $m(X\cup\SI)=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:other}]
\leavevmode\phantomsection\label{pf:other}\ResultBookmark{2}{Proof of Theorem 3}%
Proposition~\ref{prop:defectzero} shows that $h_n\to0$ at
$m_\xi$-almost every point of $\Bounded$. Proposition~\ref{prop:small}
shows that this condition has zero mass. Thus for every phase,
\[
                 m_\xi(\Bounded)=0,\qquad
                 \id_{\Bounded}(H_\xi)=0
\]
by \eqref{eq:maximal}. Now suppose $\xi\notin\Os\cup\Oa$.
Proposition~\ref{prop:projection} also excludes $\II\cup\III$.
Since $\SI\subset\Bounded$, the complement in $\Sigma$ of
$\Bounded\cup\II\cup\III$ is exactly $\Uret$. This proves
\eqref{eq:third}, and \eqref{eq:returns} gives the asserted returns.
Lemma~\ref{lem:returns} excludes eigenvalues there. The common
spectrum has zero Lebesgue measure, so the spectrum of $H_\xi$
is purely singular continuous.
\end{proof}

\end{document}